\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,float}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathrm A}
\newcommand{\C}{\mathrm C}
\newcommand{\dt}{\operatorname{det}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\bb}[1]{\mathtt{#1}}

\title{Exceptional Scattering and Permanent Drift Separation\protect\\in Lorentz-Covariant Event Ants}
\author{T. daesaka}
\date{31 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We resolve three exceptional resonant two-ant families in a collinear Lorentz-covariant event model. The integral boost parameter is $c=2\cosh\alpha\ge3$; the rotation parameter and initial separation are $r=3m$ and $k=M_m+zM_r$, where $M_j=\sinh(j\alpha)/\sinh\alpha$, $m\in\{2,4,6\}$, and $z$ is any nonnegative integer. Both ants eventually have least read period $r$, but with different permanent displacement vectors $M_r U_{d_{\A}}$ and $M_r U_{d_{\C}}$, where $U_j=(\cosh(j\alpha),\sinh(j\alpha))$. The exponent pairs are $(-67,-41)$, $(3,-25)$, and $(3,-39)$ for $m=2,4,6$, respectively. The smallest resonance, $m=2$, is structurally different from the other two. Its transient contains exactly $c^2-1$ black--white correction pairs in frame $-12$, including $c^2-2$ complete macro-intervals of length $6(1+C_6)$, where $C_j=2\cosh(j\alpha)$. There are $2c^2+34$ corrections of the evolving simple-cycle candidate. The read counts through the ants' own last corrections are polynomials of degrees 24 and 28, even though their final periods are only six. For $m=4,6$, a two-stage terminal scattering is described by explicit single-index families. We establish the full parameter range by an exact computer-assisted proof, combining congruence selection, integer-valued polynomial inequalities, Diophantine ray intersections and bounded two-index lattice counts. The infinite terminal tails and all offsets are certified; no extrapolation from sampled boosts is used.
\end{abstract}

\section{Introduction}
Langton's ant couples a deterministic walker on a spatial lattice to a binary memory \cite{langton,gajardo}. We consider instead a classical event model in which memory consists of directed signals emitted at spacetime events. The signal direction, together with the change of frame and the update of position, is specified by a relative boost. This is neither a quantum system nor a conventional fixed lattice invariant under arbitrary Lorentz boosts.

Previous studies of this model \cite{resonance,odd,even} identify a resonant family $r=3m$, $k=M_m+zM_r$. For odd $m\ge3$, a giant least read period is sustained for one ant; for ordinary even $m\ge8$ with $m\ne12$, both ants eventually have a common displacement $M_rU_3$ and least period $r$. The exceptional even values are $m=2,4,6,12$. The separate study \cite{m12} resolves the higher exception $m=12$, where a giant macrohistory suffers a further delayed scattering. The present work deals with the three smaller exceptions; it does not repeat the $m=12$ proof.

The central problem is to decide which of many persistent signals actually reach a read event and with what parity. An observed sequence of repeated reads does not establish a permanent orbit, nor does a very long finite simulation rule out a further delayed signal. We therefore specify complete compressed paths, prove all their updates and all read parities, and invoke causal uniqueness. For $m=4,6$ the paths can be compressed into ordinary one-index families. For $m=2$ they contain a second, nested index representing many macroscopically repeated intervals. The same exact arithmetic principles apply to both constructions, but the latter requires a distinct lattice-counting argument. In particular, the unusually large transient scales at $m=2$ cannot be inferred from the final read period.

This article supplies a self-contained model, candidate construction and verification method for the three cases. The finite symbolic certificates are part of the proof; supplementary code reproduces them. We distinguish general computer-assisted certification from independent formal verification or exhaustive literature review.

\section{Model and arithmetic coordinates}\label{sec:model}
Let $\alpha>0$, $c=2\cosh\alpha\in\Z$, $c\ge3$. Define
\[
 U_j=(\cosh(j\alpha),\sinh(j\alpha)),\qquad
 M_j=\frac{\sinh(j\alpha)}{\sinh\alpha},\qquad
 C_j=2\cosh(j\alpha).
\]
In exact coordinates $(2t_{\rm phys},x/\sinh\alpha)$, $U_j=(C_j,M_j)$. All vector equations below may be evaluated in these coordinates; determinants refer to them. Both scalar sequences follow
\begin{equation}
 X_{j+1}=cX_j-X_{j-1},\qquad
 (M_0,M_1)=(0,1),\quad(C_0,C_1)=(2,c).
 \label{eq:rec}
\end{equation}
For negative indices $M_{-j}=-M_j$, $C_{-j}=C_j$. We will use $P_j=M_jU_{j+1}$, valid for positive and negative indices. In particular $P_j-P_{j-1}=U_{2j}$.

\begin{definition}[Two-ant event rule]
At a read event $(X,g)$, $g$ is the integral frame index and the bit $b\in\{0,1\}$ is the parity of all previously emitted rays reaching $X$. An emitter $(Y,f)$ reaches $X$ precisely when
\begin{equation}
 X-Y=hU_{f+r+1},\qquad h\in\Z_{>0}.\label{eq:hop}
\end{equation}
The event emits a ray along $U_{g+r+1}$ independently of its read bit. The next event is
\begin{equation}
 g'=g+2-2rb,\qquad X'=X+U_{g'}.\label{eq:rule}
\end{equation}
Initially A reads at $(0,0)$, and C reads at $(kU_{r+1},2r)$, with no previous emissions. In this paper $r=3m$ and $k=M_m+zM_r$.
\end{definition}
Every step and ray hop is future timelike in physical coordinates; each step increases physical time by at least one. Simultaneous reads do not affect each other. For any finite time only finitely many reads can precede it, and so the paths are determined uniquely by induction over read times. A candidate path satisfying the initial conditions, every update and every read parity must be the actual path. This includes a candidate with an infinite compressed suffix.

The arithmetic assumption $c\in\Z$ concerns the resonance and verification, not the covariance of the geometric rule. The following exact-coordinate lattice is useful:
\[
 \Gamma=\{(x_0,x_1)\in\Z^2:x_0\equiv cx_1\pmod2\}.
\]
The vectors $U_0=(2,0)$ and $U_1=(c,1)$ form a basis of $\Gamma$. Successive pairs of $U_j$ form bases by \eqref{eq:rec}, and
\begin{equation}
 \dt(U_j,U_l)=2M_{l-j}.\label{eq:det}
\end{equation}
Thus $U_j$ is primitive in $\Gamma$. In particular, for $X,Y\in\Gamma$ one can replace \eqref{eq:hop} by two conditions:
\begin{equation}
 \dt(X-Y,U_{f+r+1})=0,\qquad
 X_0-Y_0\ge C_{f+r+1}.\label{eq:hoptest}
\end{equation}
Primitivity gives an integral multiple and the inequality ensures it is positive.

A least read period always refers to a single ant's eventual binary word indexed by its own read number. Neither the globally interleaved read word nor the full persistent memory is asserted to be periodic.

\section{Terminal classification and transient scales}\label{sec:thm}
\begin{theorem}[The smaller even exceptions]\label{thm:main}
For all integers $c\ge3$, $z\ge0$, and $m\in\{2,4,6\}$, let $r=3m$, $k=M_m+zM_r$. The two-ant event model has permanent terminal least read period $r$ for each ant. Their displacement vectors per $r$ reads are $M_rU_{d_{\A}}$ and $M_rU_{d_{\C}}$, with the exponents in Table~\ref{tab:main}.
\end{theorem}
\begin{table}[H]
\centering
\begin{tabular}{rrrrr}
\toprule
$m$&$r$&$d_{\A}$&$d_{\C}$&Least read periods (A,C)\\
\midrule
2&6&$-67$&$-41$&$(6,6)$\\
4&12&3&$-25$&$(12,12)$\\
6&18&3&$-39$&$(18,18)$\\
\bottomrule
\end{tabular}
\caption{Terminal displacements and least periods. The exponents are the rapidity indices of the displacement directions, not instantaneous frames.}
\label{tab:main}
\end{table}

\begin{theorem}[The $m=2$ correction history]\label{thm:m2}
For the standard offset $z=0$ and $m=2$, the sequence of corrections relative to the evolving simple-cycle candidates in Section~\ref{sec:m2} comprises 16 initial corrections, $N_2=c^2-1$ black--white correction pairs in frame $-12$ of C, and 20 later corrections. The total is $2c^2+34$. Between the first black of these pairs and the last black there are exactly
\begin{equation}
 K_2=c^2-2,\qquad L=C_6=c^6-6c^4+9c^2-2\label{eq:KL}
\end{equation}
complete macro-intervals, each containing $6(1+L)$ reads of C and having displacement
\begin{equation}
 G=M_6(U_{-17}+LU_{-15}).\label{eq:G}
\end{equation}
Their read word, from just after one black endpoint through the next black endpoint, is
\begin{equation}
 \bb{0}^{6}(\bb{1}\bb{0}^{5})^{L-1}\bb{1}\bb{0}^{4}\bb{1}.
 \label{eq:macroword}
\end{equation}
Here $\bb{1}\bb{0}^{5}$ denotes one black followed by five whites; the superscript on the parenthesis means concatenation. In particular the complete macro-interval read count of C scales as $6c^8$.
\end{theorem}

The correction count is relative to a specified evolving reference word, not the total number of black reads. All theorem statements about counts use the $z=0$ standard path unless otherwise stated. Section~\ref{sec:offset} gives the exact offset relation.

\begin{theorem}[Polynomial read counts]\label{thm:counts}
Set $w=c^2$. For $m=2$, let $n_{\A}$ and $n_{\C}$ be the number of reads from the respective initial events through each ant's own last correction, inclusive. Then
\begin{align}
 n_{\A}={}&6w^{12}-144w^{11}+1536w^{10}-9588w^9+38802w^8\notag\\
 &-106536w^7+201768w^6-262698w^5+230052w^4\notag\\
 &-129696w^3+43740w^2-7956w+743,\label{eq:na}\\
 n_{\C}={}&6w^{14}-168w^{13}+2124w^{12}-16020w^{11}+80220w^{10}\notag\\
 &-280788w^9+704262w^8-1276122w^7+1662108w^6\notag\\
 &-1528188w^5+959214w^4-389736w^3+94932w^2-12588w+763.
 \label{eq:nc}
\end{align}
Thus $n_{\A}\sim6c^{24}$ and $n_{\C}\sim6c^{28}$. For $m=4,6$, let $n_{\A},n_{\C}$ instead denote the finite prefix lengths before the displayed terminal cycle families in Section~\ref{sec:m46}. Put $d=r/2$ and
\begin{equation}
 s=\frac{M_{2m}}c,\qquad Q=\frac{M_{2m-2}}c+C_r,\qquad
 N=\frac{M_{5m}-M_{4m}-M_m}{M_{m-2}}.\label{eq:sQN}
\end{equation}
Then
\begin{equation}
 n_{\A}=rs+d+r+1,\qquad n_{\C}=r(Q+N+2)+m+1.\label{eq:m46count}
\end{equation}
Their leading orders are $rc^{2m-2}$ and $rc^{4m+2}$, respectively.
\end{theorem}

These counts mark explicit onsets of certified terminal cycles, not necessarily the earliest index from which the ultimate word happens to be periodic. They are also not counts at a common physical time. For example, Table~\ref{tab:counts} uses the count convention of Theorem~\ref{thm:counts}; a numerical event engine that advances both ants to the time of the last global correction may report a later prefix length for the earlier-settled ant.

\begin{table}[ht]
\centering
\begin{tabular}{r rr rr}
\toprule
 &\multicolumn{2}{c}{Exact counts at $c=3$}&\multicolumn{2}{c}{Degree in $c$}\\
$m$&$n_{\A}$&$n_{\C}$&A&C\\
\midrule
2&70,692,337,805&3,321,485,588,419&24&28\\
4&3,967&401,868,089&6&18\\
6&278,236&1,323,344,886,109&10&26\\
\bottomrule
\end{tabular}
\caption{Own-index prefix lengths and polynomial degrees. The very small terminal periods coexist with extremely large transient counts.}
\label{tab:counts}
\end{table}

\section{Compressed paths and exact arithmetic}\label{sec:verify}
The common proof methodology is as follows. An ordinary family is a tuple $(X,D,g,l,u,b)$ representing read events
\begin{equation}
 X+nD,\quad l\le n\le u,\quad n\in\Z,
 \label{eq:ordinary}
\end{equation}
in frame $g$, all with bit $b$. The endpoint $u=\infty$ is allowed. A singleton may use $D=0$ and $l=u=0$. An emission family has the same domain, and ray direction $V=U_{g+r+1}$. A double family adds $iG$ for $0\le i<K_2$, which will be needed only for $m=2$.

\subsection{Phase selection}
For any ordinary or double family with even frame $g$, define the phase $a=(g/2)\bmod r$. Let $B_{\A}=0$ and $B_{\C}=M_mU_{r+1}$ be the starting positions of the standard path (these base symbols are used only in this subsection). Every constructed read or emission family satisfies the identities
\begin{align}
 X-B_{\sigma}-P_a&\in M_r\Gamma,& D&\in M_r\Gamma,\notag\\
 U_{g+r+1}-U_{2a+r+1}&\in M_r\Gamma,&G&\in M_r\Gamma\quad\text{(if used)}.
 \label{eq:phase}
\end{align}
Each membership is verified by two exact polynomial divisions by $M_r$ and the lattice parity relation on the quotient. Positions and ray directions also belong to $\Gamma$. Consequently a necessary condition for a source phase $l$ to reach a receiver phase $a$ is
\begin{equation}
 \frac{\dt(B_{\rm recv}-B_{\rm src}+P_a-P_l,U_{2l+r+1})}{2}
             \equiv0\pmod{M_r}.\label{eq:cong}
\end{equation}
The determinant is always even by \eqref{eq:det} and the basis property. The allowed phase pairs for $m=2,4,6$ are exactly those in Table~\ref{tab:phase}; here $d=r/2$. This is a necessary, not sufficient, condition for an actual arrival. We verify every one of the $4r^2$ representatives, using division by $M_r$ and a remainder identically zero or strictly between zero and $M_r$. The certificate also checks \eqref{eq:phase} for all constructed families, including the unbounded extra emission families introduced in Section~\ref{sec:offset}.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
Source $\to$ receiver&Admissible pairs $(l,a)$\\
\midrule
Same ant&$(j,j)$ for $0\le j<r$\\
A $\to$ C&$(0,0),(2m,0),(2m,m),(d,d)$\\
C $\to$ A&$(0,0),(m,0),(m,2m),(d,d)$\\
\bottomrule
\end{tabular}
\caption{Phase filter for the three exceptional resonances.}
\label{tab:phase}
\end{table}

\subsection{Pairwise Diophantine intersection}\label{subsec:pair}
For a receiving family $(X,D)$ and a source $(Y,E)$ with ray $V$, set $e=X-Y$. For an allowed phase pair, the arrival equation is
\begin{equation}
 e+nD-pE=hV.\label{eq:pair}
\end{equation}
The determinant condition and the positive-hop condition of \eqref{eq:hoptest} become
\begin{align}
 an+bp&=f,&
 a&=\frac{\dt(D,V)}{2M_r},&
 b&=-\frac{\dt(E,V)}{2M_r},&
 f&=-\frac{\dt(e,V)}{2M_r},\
 e_0+nD_0-pE_0&\ge V_0.\label{eq:hopineq}
\end{align}
In this equation only, subscripts zero mean exact time components. The quotients are integral by the phase conditions. If $a=b=0$, a nonzero $f$ excludes the pair. When $a=b=f=0$ in the retained ordinary cases, the source is verified to be a singleton; only the time inequality remains. Otherwise obtain the exact positive gcd $g$ of $a,b$, and integers $v_1,v_2$ with $v_1a+v_2b=g$. If $g\nmid f$ there is no solution. If it divides $f$, set $n_0=v_1f/g$, $p_0=v_2f/g$. All integral solutions are
\[
 n=n_0+(b/g)j,\qquad p=p_0-(a/g)j,\qquad j\in\Z.
\]
The index bounds and \eqref{eq:hopineq} give linear lower and upper bounds for $j$. Intersect them using exact floors and ceilings, treating constant bounds separately. Real infeasibility can also be verified by eliminating one variable and cross-multiplying lower and upper bounds with positive denominators. Each nonempty solution set projects to an arithmetic progression of recipient indices; when $b=0$ the progression consists of a single recipient, and the source multiplicity is counted from the permissible $j$ interval.

For the present ordinary audits every nonempty projection is the entire receiving domain with multiplicity one, or a singleton covering the entire one-point domain. A receiver's expected bit must therefore equal the parity of the number of incoming nonempty source families. The code rejects partial projections and multiple emissions from one source to one receiver. This verifies all events in each family simultaneously, including those far in the infinite tail.

\subsection{Parameter-uniform arithmetic}
All computations are exact in the indeterminate $t=c-3$; for two nested-family audits we use $c=2t+3$ and $c=2t+4$. The domain in all cases is integral $t\ge0$. Elements may be integer-coefficient polynomials, or rational-coefficient polynomials verified to be integer-valued at all integral $t$ by evaluating at $0,\dots,d$ for degree $d$ (equivalently, the Newton binomial basis has integer finite differences). We use the following certificate rules:
\begin{enumerate}
\item A polynomial with nonnegative coefficients in $t$ and positive constant coefficient is strictly positive on the domain. Negation verifies negativity; zero is checked identically. During the computations a larger threshold may be tried for a sign, but the final threshold for each audit must be zero. This requirement is checked, so no unexamined smaller boosts remain.
\item An exact quotient is accepted only when the polynomial remainder vanishes and the quotient is integer-valued.
\item For positive integer-valued $B$, a proposed floor quotient $Q_0$ of $A/B$ is valid only if $Q_0$ is integer-valued and
$0\le A-BQ_0<B$ on the whole domain. These inequalities also certify the nonzero remainder used in modular exclusion.
\item The gcd certificate is not merely a gcd over $\Q[t]$. An integer-valued Bezout identity, a positive gcd candidate and exact integer-valued quotients of both inputs prove the ordinary integral gcd at every parameter value. If a polynomial extended gcd is unsuitable, exact specialized Euclidean divisions are used instead.
\end{enumerate}
Any failed sign, divisibility, multiplicity or completeness check is a failure of the certificate, not an assumed identity. The code runs with assertions enabled. Equations \eqref{eq:rec}--\eqref{eq:pair} and the listed domain tests reduce the general proof to finitely many exact operations without enumerating $c,n,p$.

\section{The \texorpdfstring{$m=4,6$}{m=4,6} candidates}\label{sec:m46}
Let $d=r/2$, $s,Q,N$ be given by \eqref{eq:sQN}. The certificate proves the quotient $N$ is an integer polynomial of degree $4m+2$ and that $s,Q,N$ are positive throughout the domain. In this section write
\begin{equation}
 D_I=M_rU_{r+1},\quad D_H=M_rU_{r+3},\quad D_L=M_rU_3,
 \quad E_1=M_rU_1,\quad J=M_mU_{r+1}.
\end{equation}
The two half-period corrections are at $P_d+sD_H$ (A) and $J+P_d+QD_I$ (C). The base points of the post-correction low-cycle paths are
\begin{equation}
 B^L_{\A}=sD_H+E_1,\qquad B^L_{\C}=J+QD_I+E_1.
\end{equation}
Define $T=B^L_{\C}+ND_L$, a black C read in frame zero. After $T$, the C path has the $m$ reads
\begin{equation}
 W_j=T+\sum_{v=1}^{j}U_{-2r+2v},
 \qquad g_j=-2r+2j,\qquad b_j=\one_{j=m},\quad 1\le j\le m.
 \label{eq:W}
\end{equation}
Consequently $W_m$ is black in frame $-4m$, and the next frame is $-4m+2-2r$. Set
\begin{equation}
 Y_j=W_m+\sum_{v=1}^j U_{-4m-2r+2v},\qquad
 D_F=M_rU_{3-7m}.
 \label{eq:Y}
\end{equation}
The $Y_j$ form one all-white interval; subsequent high-frame phase 1 and the other $r-1$ white phases are repeated with drift $D_F$.

\subsection{Full list of ordinary families}
Table~\ref{tab:m46a} specifies the standard path before and after both half-period corrections, with no omitted events. It uses the notation of the actual generator \code{candidate.py}; a name carrying an index denotes a separate family. In each row the actual positions are the displayed base plus $nD$ for the indicated domain. A singleton has index zero and $D=0$. The lower phase $a$ ranges from $-d+1$ to $d$. Conditions on $n$ in a row are phase dependent.

\begin{longtable}{@{}l l l l l l@{}}
\caption{Ordinary read families for $m=4,6$. Bit predicates are one if true and zero otherwise.}\label{tab:m46a}\\
\toprule
Name & Base & $D$ & Domain of $n$ & Frame & Bit\\
\midrule
\endfirsthead
\toprule
Name & Base & $D$ & Domain of $n$ & Frame & Bit\\
\midrule
\endhead
\bottomrule
\endfoot
AS$_j$ &$P_j$&$0$&$0$&$2j$&0\\
\multicolumn{6}{@{}l}{\quad $0\le j\le r$ (A initially all white)}\\[2pt]
AH$_j$ &$P_j$&$D_H$&$1:s$ if $j<d$&$2j+2r\one_{j=1}$&$\one_{j=1}$\\
&&&$1:s-1$ if $j\ge d$&&\\
\multicolumn{6}{@{}l}{\quad $1\le j\le r$, with phase $d$ named AHdwhite}\\
AHdblack &$P_d+sD_H$&$0$&$0$&$2d$&1\\[2pt]
CO$_j$ &$J+P_j$&$D_I$&$0:Q$ if $j<d$&$2j+2r\one_{j=0}$&$\one_{j=0}$\\
&&&$0:Q-1$ if $j\ge d$&&\\
\multicolumn{6}{@{}l}{\quad $0\le j<r$, phase $d$ named COdwhite}\\
COdblack &$J+P_d+QD_I$&$0$&$0$&$2d$&1\\[2pt]
AL$_a$ &$B^L_{\A}+P_a$&$0$&$0$&$2a$&0\\
AT$_a$ &$B^L_{\A}+P_a$&$D_L$&$1:\infty$&$2a+2r\one_{a=1-d}$&$\one_{a=1-d}$\\
CL$_a$ &$B^L_{\C}+P_a$&$0$&$0$&$2a$&0\\
CT$_a$ &$B^L_{\C}+P_a$&$D_L$&$1:N$ if $a<0$&$2a+2r\one_{a=1-d}$&$\one_{a=1-d}$\\
&&&$1:N-1$ if $a\ge0$&&\\
\multicolumn{6}{@{}l}{\quad $1-d\le a\le d$ (AL,AT belong to A; CL,CT to C)}\\
T &$T$&$0$&$0$&0&1\\
W$_j$ &$W_j$&$0$&$0$&$-2r+2j$&$\one_{j=m}$\\
\multicolumn{6}{@{}l}{\quad $1\le j\le m$}\\
FL$_j$ &$Y_j$&$0$&$0$&$-4m-2r+2j$&0\\
FT$_j$ &$Y_j$&$D_F$&$1:\infty$&$-4m-2r+2j+2r\one_{j=1}$&$\one_{j=1}$\\
\multicolumn{6}{@{}l}{\quad $1\le j\le r$ (FL, FT belong to C).}\\
\end{longtable}

The families must be traversed in their period and phase order, not in the order of rows. In particular AS ends at phase $r$ with white (two incoming rays cancel); A then advances through AH until its half-period correction, then AL and its eternal AT cycle. C starts at CO$_0$, advances through CO to its half-period correction, then CL, CT, $T$, $W$, FL and its eternal FT cycle. This defines the path without using observed read values.

\subsection{Connection and arrival certificates}
The order of a single-index interval is the increasing period index followed by increasing phase index. At every adjacent phase and period boundary in Table~\ref{tab:m46a}, verify
\[
 g_{\rm next}=g+2-2rb,\qquad
 X_{\rm next}=X+U_{g_{\rm next}}.
\]
The repeated period boundary is checked by translating both endpoints by the same $D$; truncated last-period boundaries are checked with their exact polynomial indices. Domains, initial events, phase membership and cardinality are verified. There are 119 connection identities and 116 ordinary read families for $m=4$, and 175 identities and 172 families for $m=6$. Both AT and FT have exactly one black phase per period and the stated terminal displacements.

All nonempty arrivals, with each source covering the entire receiving family with multiplicity one, are listed in Table~\ref{tab:m46hits}. A family not in the table receives no ray. In particular, all offset emission families are excluded, and the two sources at AS$_r$ give parity zero. The ray arriving at $W_m$ from AT$_{-m}$ is the second extra C correction after the low phase-zero event $T$. This mechanism changes only C's terminal drift, while A continues with $D_L$.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
Receiver&Source family or families\\
\midrule
AS$_r$&AS$_0$, CO$_m$\\
AH$_1$&AS$_1$\\
CO$_0$&AS$_0$\\
AHdblack&COdwhite\\
COdblack&AL$_d$\\
AT$_{1-d}$&AL$_{1-d}$\\
CT$_{1-d}$&CL$_{1-d}$\\
T&AL$_{-m}$\\
W$_m$&AT$_{-m}$\\
FT$_1$&FL$_1$\\
\bottomrule
\end{tabular}
\caption{Complete list of the 11 nonempty ordinary family pairs for each of $m=4$ and $m=6$. The two signals at AS$_r$ cancel. All other receivers outside this list are white.}
\label{tab:m46hits}
\end{table}

Applying Section~\ref{sec:verify} yields 14,848 pair checks for $m=4$, 32,680 for $m=6$, and exactly the listed arrivals. The path is causal and therefore real, and each one-black terminal word has least period $r$. Summing all finite family cardinalities gives \eqref{eq:m46count}: for A the AS block has $r+1$ reads, AH has $r(s-1)+d$ including its correction, and AL has $r$. For C the CO block through its correction has $rQ+d+1$ reads. The CL block, CT block and $T$ have $r+r(N-1)+d$ reads, then W has $m$ and FL has $r$. These are polynomial identities, not a statement that both ants switch at the same time.

\section{The \texorpdfstring{$m=2$}{m=2} candidate path}\label{sec:m2}
The smaller resonance $r=6$ is not obtained by substituting $m=2$ into \eqref{eq:sQN}: $M_{m-2}=0$. Its initial scatterings also differ from those of $m=4,6$. We specify its path by a finite correction recipe, together with an explicit repeated history. To avoid confusion with the indices in \eqref{eq:KL}, the index of a read within a simple candidate cycle is denoted $j\in\{0,\ldots,5\}$.

\subsection{Six-read templates and correction operator}
For a starting position $X$, frame $g$ and black phase $b_*$, set $X_0=X$, $g_0=g$, and for $j=0,\ldots,5$ construct
\begin{equation}
 b_j=\one_{j=b_*},\qquad
 g_{j+1}=g_j+2-12b_j,\qquad X_{j+1}=X_j+U_{g_{j+1}}.
 \label{eq:template}
\end{equation}
Then $g_6=g_0$ and the candidate is a translated repetition with $D=X_6-X_0$. Each phase forms an ordinary family $X_j+nD$, $n\ge0$. To correct the $k$th phase of period index $q\ge0$, retain the ordinary prefix families with
\begin{equation}
 0\le n\le q\ \ (j<k),\qquad
 0\le n\le q-1\ \ (j\ge k).
 \label{eq:cut}
\end{equation}
Omit empty domains. Replace the event at $X_k+qD$ by the opposite bit $b$, retaining its frame $g_k$. Denote this event by the correction name, and start the next template at $X_k+qD+U_{g_k+2-12b}$, with new frame $g_k+2-12b$ and black phase $5$ if $b=1$, or $0$ if $b=0$. This construction certifies the update at every boundary directly through \eqref{eq:template}. A correction is therefore relative to the current template, not to a fixed starting guess.

For a template started immediately after a named correction $F$, write $F.j$ for the family at phase $j$. Initially the A template is called Ainit, with $X=0$, $g=0$, $b_*=5$; Cinit has $X=cU_7$, $g=12$, $b_*=0$. No offset is included yet.

A correction index $q$ is specified either by a polynomial or by a source-family name in Tables~\ref{tab:initial}, \ref{tab:post}. For a named source, take the least nonnegative $q$ such that the receiver phase $k$ is reached from this source: use \eqref{eq:pair} with $n=q$, set the source parameter $p$ in its retained range, and impose \eqref{eq:hopineq}. For the sourced corrections the exact Bezout and bounds procedure in Section~\ref{subsec:pair} gives this $q$ and an integral positive hop. This is only a way to construct a candidate; it does not, on its own, prove that an actual read must change at $q$, because another source may cancel the signal or cause an earlier change. The complete audit below justifies the whole recipe. A named source is not necessarily the only signal arriving at that phase.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccrrl@{}}
\toprule
Correction&Ant&Phase $k$&Frame&New bit&Index $q$ or source whose arrival gives $q$\\
\midrule
$F_0$&A&5&10&0&0\\
$F_1$&A&0&12&0&0\\
$F_2$&A&2&6&1&Cinit.3\quad ($q=c^2-3$)\\
$F_3$&A&5&6&0&0\\
$F_4$&C&3&6&1&$F_3$\quad ($q=C_6+1$)\\
$F_5$&C&2&0&1&0\\
$F_6$&A&0&8&0&$F_5$.1\\
$F_7$&C&5&0&0&$c^2-4$\\
$F_8$&A&1&0&1&$F_7$\\
$F_9$&A&5&0&0&0\\
$F_{10}$&A&3&$-4$&1&$F_5$.1\\
$F_{11}$&A&1&$-12$&1&0\\
$F_{12}$&A&3&$-16$&1&0\\
$F_{13}$&C&1&$-8$&1&$F_{12}$\\
$F_{14}$&C&5&$-8$&0&0\\
$F_{15}$&A&5&$-16$&0&0\\
$M_{0B}$&C&3&$-12$&1&$F_{15}$\\
\bottomrule
\end{tabular}
\caption{Initial correction recipe for $m=2$. The first 16 rows are the initial corrections. The last row is the first black endpoint of the subsequent repeated history. A source name without a displayed polynomial is evaluated by the exact minimum-index rule.}
\label{tab:initial}
\end{table}

\subsection{The complete macro-intervals}\label{subsec:macro}
Let $T$ denote the position of $M_{0B}$. The first black endpoint leads to six low-frame reads, the last of which is a white correction to the current expected black. Denote this white correction by $M_{0W}$. Its recipe is $(k,q,b,g)=(5,0,0,-12)$. The new template has high black phase 0. Its phase 5 at period index $q=L-1$ is corrected from white to black at $M_{1B}$, with $L$ as in \eqref{eq:KL}. The displacement from $M_{0B}$ to $M_{1B}$ is $G$ in \eqref{eq:G}. The calculations using \eqref{eq:template} and \eqref{eq:cut} thus give \eqref{eq:macroword} and the length $6(1+L)$.

Instead of applying this operation repeatedly, use the following double-index family description. For $j=1,\ldots,6$ put
\[
 P'_j=M_jU_{j+1-24},\quad D'_L=M_6U_{-17},\quad D'_H=M_6U_{-15}.
\]
At macro-index $i=0,\ldots,K_2-1$, the position of the phase-$j$ event with inner index $a$ is
\begin{equation}
 T+iG+P'_j+aD'_H.\label{eq:double}
\end{equation}
For $a=0$ all six phases are white in frames $2j-24$ (the last is $M_{iW}$). For $1\le a\le L$, phases $j=1,\ldots,5$ take frames $2j-24+12\one_{j=1}$ and bits $\one_{j=1}$. For $j=6$ the range $1\le a<L$ is white in frame $-12$; $a=L$ is the black terminal event $M_{(i+1)B}$. These are thirteen double families: six low, six high and one terminal. Their disjoint domains cover exactly the $K_2$ complete intervals, excluding $M_{0B}$ and including $M_{K_2 B}$. Since $P'_6=D'_L$, the last position of interval $i$ is $T+(i+1)G$.

The event $M_{K_2B}$ occurs at $T+K_2G$ in frame $-12$ and is already represented in the double history. From just after it, start the template at $T+K_2G+U_{-22}$ in frame $-22$, black phase 5. Apply the last white correction, denoted LastW, by $(k,q,b,g)=(5,0,0,-12)$. This is $M_{K_2W}$, not an additional pair. From there the ordinary correction recipe in Table~\ref{tab:post} applies. Thus a total of $K_2+1=N_2$ black endpoints and white corrections are included, with no duplicated endpoint.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccrrl@{}}
\toprule
Correction&Ant&Phase $k$&Frame&New bit&Index $q$ or source\\
\midrule
$H_0$&C&2&$-18$&1&$F_{15}$.4\\
$H_1$&C&5&$-18$&0&0\\
$H_2$&C&4&$-20$&1&$F_{15}$.5\\
$H_3$&C&5&$-20$&0&0\\
$H_4$&C&3&$-24$&1&$F_{15}$.5\\
$H_5$&C&2&$-30$&1&$F_{15}$.4\\
$H_6$&C&2&$-36$&1&0\\
$H_7$&A&1&$-24$&1&$H_4$.1\\
$H_8$&A&3&$-28$&1&0\\
$H_9$&A&5&$-28$&0&0\\
$H_{10}$&C&5&$-36$&0&0\\
$H_{11}$&A&1&$-36$&1&$H_6$\\
$H_{12}$&A&5&$-36$&0&1\\
$H_{13}$&A&3&$-40$&1&$H_6$.1\\
$H_{14}$&A&1&$-48$&1&0\\
$H_{15}$&A&3&$-52$&1&0\\
$H_{16}$&A&1&$-60$&1&0\\
$H_{17}$&A&3&$-64$&1&0\\
$H_{18}$&C&5&$-36$&1&$H_{14}$\\
$H_{19}$&A&5&$-64$&0&0\\
\bottomrule
\end{tabular}
\caption{The 20 late corrections for $m=2$, in physical time order. After the last correction of each ant, the corresponding template is continued indefinitely.}
\label{tab:post}
\end{table}

\subsection{Tail and correction count identities}
The templates after $H_{19}$ (A) and $H_{18}$ (C) are the unbounded final families; from \eqref{eq:template}, they have precisely one black phase per cycle. Their displacement vectors evaluate to $M_6U_{-67}$ and $M_6U_{-41}$. The count of corrections is $16+2N_2+20=2c^2+34$. For a correction with period index $q$ and phase $k$, the number of reads through the correction since the start of its template is $6q+k+1$. The construction tracks the two separate prefix counts and advances C through the repeated part by $6K_2(1+L)$. Summation yields the polynomials \eqref{eq:na}, \eqref{eq:nc}.

For clarity, Table~\ref{tab:degrees} records the degrees of the nonconstant correction indices obtained from the minimum-index rule. The table and the explicit recipe define all indices without requiring interpolation or the numerical detection of any late event. All nonconstant entries are monic. The exact polynomial expressions are produced by the supplementary generator.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
Correction&Degree of $q$&Correction&Degree of $q$\\
\midrule
$F_2$&2&$H_0$&4\\
$F_4$&6&$H_2$&6\\
$F_6$&10&$H_4$&6\\
$F_7$&2&$H_5$&6\\
$F_8$&8&$H_7$&20\\
$F_{10}$&12&$H_{11}$&16\\
$F_{13}$&16&$H_{13}$&24\\
$M_{0B}$&10&$H_{18}$&28\\
\bottomrule
\end{tabular}
\caption{Nonconstant ordinary correction-index degrees. The repeated internal correction $M_{1B}$ has $q=L-1$ of degree six. Other explicitly specified indices in the recipe are constants.}
\label{tab:degrees}
\end{table}

\section{Certifying the repeated history}\label{sec:macroproof}
It remains to prove the candidate recipe legal, rather than just plausible. The complete standard path constructed in Section~\ref{sec:m2} consists of 226 ordinary families and the thirteen double families from \eqref{eq:double}. There are six additional emission-only families for the offset extension. The exact generator verifies all domains, the phase representatives and \eqref{eq:phase}, the time order of the initial and late corrections, the exact increment $G$ between consecutive macro endpoints, the read increment $6(1+L)$, and the boundary at the last endpoint. The two infinite suffixes are included in the arrival tests.

\subsection{Excluding signals between different macros}
By the same-ant part of the phase filter, a C ray can reach another C event only at the same phase. Within one macro, the common phase offsets are $P'_j$ in \eqref{eq:double}. For events in distinct macro-indices, with target later by $d_i\ge1$, the difference between same-phase positions is
\begin{equation}
 d_iD'_L+(d_iL+a-b)D'_H,\qquad 0\le a,b\le L.
 \label{eq:separate}
\end{equation}
The coefficient of $D'_L$ is positive, and that of $D'_H$ is nonnegative. Since $D'_L\parallel U_{-17}$ and $D'_H\parallel U_{-15}$ are future timelike, the positive combination \eqref{eq:separate} has rapidity strictly less than $-15\alpha$. Yet the minimum frame of an emitter in the thirteen families is $-22$, so its ray direction has index at least $-15$. The combination cannot be aligned with an emitted ray. This excludes every inter-macro C self-arrival, independent of $K_2$ or the number of reads. For the same macro use the ordinary solver with the macro index fixed: among the $13^2$ family pairs only the low phase-1 source to the high phase-1 receiver survives. This supplies one ray per high phase-1 event, as required by the repeated word. The remaining black terminal events must be supplied externally.

\subsection{A terminal ray for each macro}
Let $S$ be the ordinary source family $F_{15}.5$ with base $Y$ and drift $E$. Let $V=U_{g_S+7}$ be its emission direction and $R=T+G$ the first complete macro endpoint. The ray connecting this source family to the $i$th complete endpoint satisfies
\[
 R+iG-(Y+p(i)E)=h(i)V.
\]
The denominator $\dt(E,V)$ is nonzero, and solving the determinant equation gives
\begin{align}
 p(i)&=p_0+i p_1,&
 p_0&=\frac{\dt(R-Y,V)}{\dt(E,V)}=c^2-3,\
 p_1&=\frac{\dt(G,V)}{\dt(E,V)}=c^2-2.\label{eq:pwitness}
\end{align}
The vector identity and the exact integer-valued affine function $h(i)=h_0+ih_1$ are checked by polynomial division of the exact time component by $V_0$ and verification of both vector components. Checking $p(i)$ in the retained source range and $h(i)>0$ at $i=0$ and $i=K_2-1$ suffices for all intermediate indices by linearity. The last source index is $c^4-4c^2+3$. Hence there is an explicit distinct arrival to every one of the $K_2$ black terminal events. To certify the entire history, we must prove that there are no additional external arrivals at any of the double-family events. This is done by counting all possible arrivals, not by assuming that the source of \eqref{eq:pwitness} is the only relevant one.

\subsection{Nested-family Diophantine counting}\label{subsec:nested}
A double-family--ordinary-family intersection in either direction is described by
\begin{equation}
 e+aD+iG'+pE'=hV,\quad
 l_a\le a\le u_a,\quad 0\le i<K_2,\quad
 l_p\le p\le u_p,\quad h\ge1.
 \label{eq:nested}
\end{equation}
The signed vectors $G',E'$ and $D$ depend on which family is the receiver; $p$ is the ordinary index and $a,i$ the bounded double index. If $\dt(E',V)\ne0$, eliminate $p,h$ by determinants:
\begin{equation}
 p=-\frac{\dt(e+aD+iG',V)}{\dt(E',V)},\qquad
 h=\frac{\dt(E',e+aD+iG')}{\dt(E',V)}.
 \label{eq:eliminate}
\end{equation}
The divisibility constraint on $p$ is a congruence in $a,i$, and all bounds translate to linear inequalities after choosing the sign of the denominator. Once $p$ is integral, alignment in $\Gamma$ ensures integral $h$. A singleton ordinary source or receiver can instead be eliminated directly. If the ordinary drift is parallel to $V$ but nonzero, the determinant condition and the maximal available time difference give a necessary overcover of the admissible bounded double indices. A zero count of this overcover suffices to exclude the pair; the positive count in this proof occurs only for the nonparallel source already witnessed in \eqref{eq:pwitness}.

Here is the exact lattice counting used for these bounded two-index domains. It is given explicitly to distinguish complete enumeration of congruence classes from sampling possible arrivals.
\begin{enumerate}
\item Reject real-infeasible linear inequalities by Fourier--Motzkin elimination. Given a set of congruences
$u a+v i+w\equiv0\pmod{m_0}$, construct their common integer solution lattice incrementally in the triangular form
\begin{equation}
 a=a_0+H x,\qquad i=i_0+Jx+K'y,\quad x,y\in\Z,\quad H,K'>0.
 \label{eq:lattice}
\end{equation}
Initially use all of $\Z^2$. After substitution, a new congruence is $A x+B y+D\equiv0\pmod{m_0}$. Solve $Ax+D\equiv0\pmod{\gcd(B,m_0)}$, which either has no solution or is one arithmetic progression for $x$. For that progression solve for $y$ with the inverse of $B/\gcd(B,m_0)$ modulo $m_0/\gcd(B,m_0)$. Substituting these solutions updates \eqref{eq:lattice}. Each new congruence is checked at the base and along both basis vectors. This is an exhaustive parameterization, since each step solves a linear congruence in an unrestricted integer variable.
\item Substitute \eqref{eq:lattice} into the inequalities. The bounds on $a$ ensure a finite range of $x$. Bounds with nonzero $y$ coefficient give lower and upper rational affine functions of $x$. For each possible active lower/upper pair $(L(x),U(x))$, intersect the $x$ bounds with the comparisons to all other lower/upper functions and with $L(x)\le U(x)$. Comparisons reduce to linear bounds; ties are assigned by a fixed order, so the active intervals partition the permissible domain without duplicate counts. For integral coefficients, strict comparison after cross-multiplication is implemented by a unit difference.
\item On a resulting integer interval $x\in[\ell,u]$, the number of allowed $y$ is $\lfloor U(x)\rfloor-\lceil L(x)\rceil+1$. Sum it exactly:
\begin{equation}
 \sum_{x=\ell}^u \left(\lfloor U(x)\rfloor+\lfloor -L(x)\rfloor+1\right).
 \label{eq:sum}
\end{equation}
The real comparison $L\le U$ ensures nonnegative counts (possibly zero). Use the Euclidean floor-sum identity, not enumeration of $x$. For $F(n,m,a,b)=\sum_{x=0}^{n-1}\lfloor(ax+b)/m\rfloor$ with $m>0$, first extract quotient parts of $a,b$ to reduce them to $0\le a,b<m$. The extracted contribution is $\lfloor a/m\rfloor n(n-1)/2+\lfloor b/m\rfloor n$. With reduced coefficients, if $an+b<m$ the remaining sum is zero; otherwise use the transpose of its lattice-point diagram,
\[
 F(n,m,a,b)=F\left(\left\lfloor\frac{an+b}{m}\right\rfloor,
 a,m,(an+b)\bmod m\right).
\]
The modulus decreases after reduction, and this gives the usual Euclidean recursion. All quotient and remainder operations for parameter-dependent coefficients use the uniform certificates of Section~\ref{sec:verify}. The final count is an integer-valued polynomial verified nonnegative. 
\end{enumerate}
The computation reuses exact Bezout identities, congruence inverses, signs and floor bounds. For three ordinary-to-double pairs a quotient is not uniform in the undivided parameter; splitting $c=2t+3$ and $c=2t+4$ gives uniform certificates for each parity, each starting at $t=0$. This is an exhaustive split of all integral boosts $c\ge3$, not finite base-case testing.

\subsection{Global parity audit}
The following outcomes complete the proof:
\begin{itemize}
\item Ordinary recipients versus ordinary and extra sources: all nonzero contributions cover the full receiving family once. Exactly 46 pairs are nonzero. The parity equals the expected bit for every one of the 226 ordinary families.
\item Ordinary recipients versus all double-family sources: every pair has count zero.
\item Double recipients versus all ordinary and extra sources: the only nonzero count is $K_2$ for the $F_{15}.5$ source and the terminal family. This holds in both parity branches. Section~\ref{subsec:macro} and \eqref{eq:pwitness} identify one positive-hop witness for each endpoint, so there is no missing endpoint and no additional external ray.
\item Within each macro there is one nonempty pair, as described above. Between macros, \eqref{eq:separate} gives exclusion.
\end{itemize}
Consequently every read bit in the candidate is correct, including after the final corrections and throughout the infinite final suffixes. The six-step construction fixes all successive states. By causal uniqueness the candidate is the actual trajectory. This proves Theorems~\ref{thm:main}--\ref{thm:counts} for $m=2$ at standard offset.

\section{All nonnegative offsets}\label{sec:offset}
We now prove the shift relation used in all three cases. Put $D_I=M_rU_{r+1}$. The first ant in isolation reads white at $0,P_1,\ldots,P_{r-1}$ and then black at $P_r=D_I$ in frame $2r$. The recurrence of the all-white cycle gives $P_j-P_{j-1}=U_{2j}$. Thereafter the pattern repeats with a black phase-zero endpoint and white phases $j=1,\ldots,r-1$. To justify this isolated motion, the same phase filter follows from the same-ant determinant condition on $P_j$ and the phase-lifted frames. Same-phase event differences are parallel to $D_I$. At $j\ne0$ the emitted ray $U_{2j+r+1}$ is not parallel to $U_{r+1}$. At phase zero only the original emitter in frame zero produces a ray parallel to $D_I$; it reaches each later endpoint once. Every subsequent black endpoint is in frame $2r$ and emits along $U_{3r+1}$, which is not parallel to $D_I$. This gives the stated isolated parities and the exact cycle by causal uniqueness.

Increasing $z$ shifts the initial C event by $zD_I$. It is later than the A event at $zD_I$; no C ray can reach any event preceding that event. Translate the paths by $-zD_I$. At the translated origin, for $z>0$ the actual A read has frame $2r$ and bit one, whereas the standard candidate has frame zero and bit zero. Both updates have next frame two and the same position. The earlier original A ray along $U_{r+1}$ replaces the standard candidate's ray along the same line from the origin: their arrival sets after the origin agree since $zD_I$ is a positive integral multiple of $U_{r+1}$ and all subsequent events have larger time than the origin.

The actual additional emissions through and before the origin are contained in the following infinite overcover of emission families:
\begin{align}
 E_0&:\quad -nD_I,\quad g=2r,\quad n\ge0,\notag\\
 E_j&:\quad P_j-nD_I,\quad g=2j,\quad n\ge1,\quad 1\le j<r.\label{eq:offset}
\end{align}
They include the extra $U_{3r+1}$ ray at the actual translated origin. These families satisfy the same phase membership conditions and their arrivals at all ordinary and double recipient families are excluded by the certificates. Thus none affects the standard path after the origin. The earlier original ray supplies exactly the actual black at the translated origin; the candidate origin has a white read because no preceding original ray exists in its own initial condition. This boundary case changes neither the next frame nor the subsequent read word. The translation and the addition of the isolated prefix therefore prove the all-offset result. The A count at the corresponding terminal onset increases by $rz$; C's own prefix count is unchanged.

\section{Verification results and reproducibility}\label{sec:results}
The total counts of family pairs are given in Table~\ref{tab:audit}. They count receiver--source family combinations, not individual read pairs; phase-rejected combinations are included. The two parity branches of the external-to-macro test are counted separately. The inter-macro self-exclusion is geometric and does not require enumerating the $K_2^2$ possible macro pairs.
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Audit&Family pairs&Nonzero pairs&Result\\
\midrule
$m=4$ ordinary&14,848&11&All parity checks pass\\
$m=6$ ordinary&32,680&11&All parity checks pass\\
$m=2$ ordinary/ordinary and extra&52,432&46&All parity checks pass\\
$m=2$ ordinary/macro&2,938&0&No arrival\\
$m=2$ macro/ordinary and extra, odd $c$&3,016&1&$K_2$ terminal arrivals\\
$m=2$ macro/ordinary and extra, even $c$&3,016&1&$K_2$ terminal arrivals\\
$m=2$ within macro&169&1&High phase 1\\
\midrule
Total&109,099&&\multicolumn{1}{l}{Unresolved/partial: zero}\\
\bottomrule
\end{tabular}
\caption{Exact full-parameter pair audit. For each pair the certificate tests a whole index domain, possibly infinite. One nonzero macro/ordinary pair means $K_2$ distinct single arrivals, confirmed by \eqref{eq:pwitness}.}
\label{tab:audit}
\end{table}

In the smaller exception, the 52,432 ordinary pair attempts reduce by phase exclusion to 7,801 candidates. The remaining ordinary solver outcomes are 7,045 real infeasibility exclusions, 612 parallel exclusions, 35 integer-bound exclusions, 22 modular exclusions, 41 collinear-singleton bound exclusions, and 46 complete nonempty projections. For A and C's combined ordinary recipients the final parities agree. The $m=2$ certificate checks 245 phase-family memberships (226 ordinary, 13 double, 6 extra), and 144 representatives. The $m=4,6$ phase-filter counts are 576 and 1,296 representatives and 128 and 190 memberships, respectively. The endpoints and adjacent read updates are checked as described above; all ordinary and double index bounds are exact. No case is bridged by extrapolation from a finite sample.

Complementary fixed-parameter testing uses previous exact integer jump certificates for $c=3,\ldots,12$ and $m=2$. All 1,630 correction positions and read indices agree with the present symbolic recipe. The 120 terminal phase records, including cases in which the numerical engine advanced one ant farther than its own last correction, match the corresponding shifted symbolic tail positions, bits, frames and drifts. The previous numerical engine shares its intersection implementation between generation and fixed-case verification; these tests are crosschecks, not an independent proof or premises of the all-parameter certificate. The two-dimensional lattice counter is additionally compared with explicit enumeration in 1,000 small bounded instances with a recorded deterministic seed. The ordinary $m=2$ audit was run as a single pass and as eight shards with identical results. During preparation of this manuscript, all 109,099 pair checks were re-executed; the new certificates agree with the saved results, and the finite-prefix cardinalities for $m=4,6$ were independently summed from the compressed families.

\subsection{How to reproduce}
The source archive accompanies this manuscript. It contains two separate code directories (for $m=2$ and for $m=4,6$), exact certificate records, the earlier integer crosschecks, and a SHA-256 manifest. The ordinary verifier runs over polynomials in $t$, and the nested verifier over the two parity branches of $c$ with $t\ge0$. With Python 3 and SymPy 1.14.0, run the supplied commands in the archive's README. Assertions must be active. Each ordinary audit must exhaust its declared pair count; the nested certificate aggregates all shards, checks that there are no failed or partial results and verifies the constructive endpoint witness. The optional numerical verification uses Node.js and exact integer arithmetic. The data and code are supplied in the paper-specific verification archive at \href{https://github.com/daesaka/langton-small-exceptions-verification}{the paper-specific GitHub repository}.

\section{Discussion and conclusions}
The smaller exceptions reveal a sharp distinction between eventual dynamics and long transient histories. For $m=4,6$ the drift separation is produced by an additional C scattering after a long low-drift interval. In $m=2$, both ants are driven to very negative frames, with a finite but long series of repeated correction pairs. The polynomial exponent 28 for C's terminal prefix is much larger than the exponent eight of the complete repeated macro-interval read count. The later scattered histories, not just the repeated word, are essential to explaining the final behavior. The simple terminal periods do not encode this delay.

Combining the present results with the separately established classes in \cite{odd,even,m12} gives the following classification for $m\ge2$ within the specified resonant collinear family.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Class&Least read periods (A,C)&Terminal drift information\\
\midrule
Odd $m\ge3$&$(r,r(1+C_{4m-2}))$&Giant read period \cite{odd}\\
Even $m\ge8$, $m\ne12$&$(r,r)$&Common $M_rU_3$ \cite{even}\\
$m=2$&$(6,6)$&$M_6U_{-67},M_6U_{-41}$\\
$m=4,6$&$(r,r)$&$M_rU_3,M_rU_{3-7m}$\\
$m=12$&$(36,36)$&$M_{36}U_{-105},M_{36}U_{-35}$ \cite{m12}\\
\bottomrule
\end{tabular}
\caption{Position of the present three cases within the resonant family. The cited results are separate manuscripts; this paper proves only the three displayed smaller exceptions.}
\label{tab:classification}
\end{table}

The conclusion here is an all-integer, all-offset permanent terminal classification for $m=2,4,6$, supported by exact symbolic and lattice-count certificates. The smaller exceptions cannot be handled simply by the common-drift theorem, and the limit $m=2$ is algebraically singular in the ordinary exceptional-index quotient. The nested-family method handles this extra structure without storing its polynomially large event prefix (exponential in the bit length of the boost parameter).

The scope is deliberately restricted: these results do not solve arbitrary $r,k$, noncollinear motion, the case $m=1$, or general many-ant transport. They do not assign a period to the full spacetime memory or prove a statement about a continuous boost interval. The certificates constitute a computer-assisted mathematical proof under the stated exact arithmetic and algorithmic checks; no independent formalization, external peer review or exhaustive novelty assessment is asserted.

\section*{Data and code availability}
The exact verification code, polynomial and family outputs, fixed-parameter crosschecks and execution instructions are available at \href{https://github.com/daesaka/langton-small-exceptions-verification}{the paper-specific GitHub repository} with a SHA-256 manifest.

\end{document}